\documentclass[10pt,letterpaper]{article}
\usepackage[margin=1.08in,top=.94in,bottom=.86in,headheight=20pt,headsep=12pt,footskip=24pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,enumitem,xcolor,titlesec,fancyhdr,caption,booktabs}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=1pt,topsep=2pt,parsep=1pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{10pt plus 2pt}{3pt}
\newtheoremstyle{tidy}{6pt}{6pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\ve}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\vspace{2.5pt}\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{20.9}{25}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\footnote{ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}. See ``A note on process'' for authorship and review status.}\hfill{\small\sffamily\color{dim}January 3, 2027}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}
\newcommand{\shorttitle}{Do links attract links?}
\hypersetup{pdftitle={Do links attract links?},pdfauthor={Adam Guetz},pdfkeywords={growing networks, preferential attachment, cumulative advantage, pure birth process, Cox process, identifiability, moment problem, state dependence, unobserved heterogeneity}}

\pdftrailerid{}
\begin{document}
\abovedisplayskip=5pt plus 2pt minus 2pt\belowdisplayskip=5pt plus 2pt minus 2pt
\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=4pt plus 2pt minus 2pt
\front{Do links attract links?}{When a hidden cause looks the same, and what the dates can show}

\noindent Some papers are cited again and again. Perhaps every citation brings further ones, because people find a paper through the papers that cite it. Or perhaps citations do nothing, and something that we do not see, such as quality or a fashion, is behind all of them. In both stories a few papers end up with many citations. Can the dates tell the stories apart?

Here is a case in which nothing can. In the first story a member of a network gets its first link at the rate $1$, and every link closes half of the gap to $3$. So the rate is $1$, then $2$, $2.5$, $2.75$ and so on. In the second story links have no influence at all. Every member has a hidden rate, one of the numbers $3$, $1.5$, $.75$, \dots, and now and then it doubles, at moments of its own, until it has reached $3$. If the chances are chosen well, \textbf{every history of dates is exactly as likely in one story as in the other} (Figure~\ref{stories}). No amount of such data, and no method, can show whether links attract links.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{stories.pdf}
\caption{Two stories for the same data. \emph{Left:} one history with six links. In the first story every link raises the rate. In the second a hidden rate doubles at moments of its own, and links come by chance at this rate. \emph{Right:} the number of links up to the date 2 has the same chances in both stories.}
\label{stories}
\end{figure}

The reason is that \emph{learning looks like influence}. In the second story a link changes nothing, but it is news: whoever sees it has to expect a higher hidden rate than before. After $n$ links, whatever their dates, the expected hidden rate is exactly the rate of the first story.

So when can an influence of links be read as news about a hidden cause, and when not? This note gives exact answers for rules in which the rate of a new link depends on the date and on the numbers of earlier links, as in many models of growing networks \cite{VAHS,FRFC}. Table~\ref{glance} has the main cases. If popularity attracts like a power $(1+n)^\beta$ with an exponent between $0$ and $1$, the dates alone can never show it. But influence can show if the pull of the links outlasts a member's own attraction, if one kind of link acts on another but not the other way round, or if links get lost. For each of these there is a simple test. Hidden causes can imitate much more if two members can link only once and every pair may have a hidden rate of its own.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}p{.44\linewidth}p{.25\linewidth}p{.24\linewidth}@{}}
\toprule
\raggedright Rate of a new link after $n$ links & \raggedright Hidden cause & \raggedright Can it look the same?\tabularnewline
\midrule
\raggedright Popularity with an exponent, $h(t)\,(1+n)^\beta$ & \raggedright a rate for each member & \raggedright exactly if $0\le\beta\le1$\tabularnewline
\raggedright Own attraction and pull, $a(t)+b(t)\,n$ & \raggedright a rate for each member & \raggedright exactly if $a/b$ never falls\tabularnewline
\raggedright The same two rules, if each of four or more others can link only once & \raggedright a rate for each member & \raggedright exactly in the same cases\tabularnewline
\raggedright If two members can link only once: popularity of the target, with any exponent; or, without directions, a factor for each common friend & \raggedright a bounded rate for each pair & \raggedright yes\tabularnewline
\raggedright One kind of link speeds up another, but not the other way round & \raggedright a bounded rate for each kind & \raggedright no\tabularnewline
\raggedright Present links attract new ones, and links get lost at rates that do not depend on their number & \raggedright bounded rates, also for the losses & \raggedright no\tabularnewline
\bottomrule
\end{tabular}
\caption{When can a hidden cause make every history exactly as likely as the rule does? For the last two rows, Section~\ref{close} says what is assumed.}
\label{glance}
\end{table}

\section{One kind of link}

Take one member. Links to it come one after another, the same partner may link again, and no link gets lost. After $n$ links the next one comes at the rate $\Lambda_n(t)>0$, which is a continuous function of the date $t$. This is the \emph{rule}, in technical words a pure birth process. It starts without links at the date $0$. We look at it up to a date $T$, and suppose that only finitely many links come in this time.

A \emph{hidden cause} is a random rate $z(t)\ge0$ on which the links have no influence. It may differ from member to member and change with time in any way, but its integral up to $T$ is finite. Given $z$, links come by chance at this rate. In technical words, they are a Poisson process if $z$ is known, and a Cox process if it is not. If all dates up to $T$ have the same joint law as under the rule, call the hidden cause a \emph{twin} of the rule. (To allow any random measure in the place of $z\,dt$ would change nothing, as the appendix shows.)

When does a rule have a twin? In rough words, the pull of the links must not gain with time, and what a further link tells must wear off in a regular way. The exact condition is about moments.

\begin{theorem}\label{one}
The rule has a twin if and only if
\begin{enumerate}
\item for all dates $s<t$ there is a measure $\nu\ge0$ on $0\le x<\infty$ such that, for $k=1,2,\dots$,
\[
\log\frac{\Lambda_{k-1}(t)}{\Lambda_k(t)}-\log\frac{\Lambda_{k-1}(s)}{\Lambda_k(s)}+\int_s^t\bigl(2\Lambda_k-\Lambda_{k-1}-\Lambda_{k+1}\bigr)\,du=\int x^{k-1}\,\nu(dx),
\]
\item the products $\Lambda_0(T)\,\Lambda_1(T)\cdots\Lambda_{n-1}(T)$, $n=0,1,2,\dots$, are the moments of a measure on $0\le x<\infty$.
\end{enumerate}
\end{theorem}

What this means is best seen in examples. All functions of the date are continuous.

\begin{corollary}\label{rules}
Let $a$, $b$ and $h$ be positive.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The rates $a(t)+b(t)\,n$ have a twin if and only if $a/b$ never falls.
\item The rates $h(t)\,(1+n)^{\beta(t)}$ have a twin if and only if $0\le\beta\le1$ at all dates and $\beta$ never rises.
\item The rates $h(t)\,\lambda(n)$ have a twin if and only if the differences of $\lambda$ alternate in sign: the steps $\lambda(n+1)-\lambda(n)$ are never negative, their steps never positive, the steps of these never negative, and so on.
\end{enumerate}
\end{corollary}

\lead{Own attraction and pull} In (a), $a$ is the attraction that a member has by itself at the date or age $t$, and every link adds the pull $b$. If both fade together, $a/b$ is constant, and a twin is well known: every member has a constant quality, and one curve of attention is the same for all. If the own attraction gains against the pull, the hidden rates have to change with time. \textbf{But if the pull gains, no hidden cause can look like this.} It gains, for example, if a paper loses its own attraction with age while its citations go on attracting others.

\lead{Popularity} In (b), a constant exponent has a twin exactly from $0$ to $1$. So plain proportional growth, $\beta=1$, which is called preferential attachment, is the boundary. Above it, one member of a growing network gets nearly all links \cite{KRL}. Between $0$ and $1$, an exponent that falls with time can be imitated, and one that rises cannot.

\lead{Other rules} Sequences $\lambda$ as in (c) are called completely alternating \cite[p.~134]{BCR}. So the rule $3-2/2^n$ of the introduction has a twin, and so has $1+\log(1+n)$. But $\min(1+n,3)$ has none, although its steps never grow.

\lead{Why} Seen through a hidden cause, the links of one member are like draws from one bag, and every member has a bag of its own. So among members with equally many links, two links of the same member lie on the same side of a cut in time at least as often as two links of different members. If the pull gains, the opposite happens: the first link comes from the member's own attraction and tends to be early, and the second comes from the pull and tends to be late. In (c), news wears off. The tenth link cannot tell more about a hidden rate than the first, so the steps of the rate cannot grow.

\lead{What a twin looks like} The proof builds one. Apart from a weight for each path, its hidden rate at $t$ is a product of independent random numbers: one for the last date $T$, and one for each of the short steps on the way back from $T$ to $t$. If the measure $\nu$ of a step sits on finitely many points, its number is easy to describe. It is a fixed factor, multiplied by $x$ a random number of times for every point $x\ne1$. This is a Poisson number with the mean $w/(x-1)^2$, where $w$ is the weight of the point. A weight at $x=1$ gives a lognormal factor, like many tiny random steps. In general the proof takes limits.

\lead{If quality is constant} If the rule has a twin, the left side in (i) is $0$ for all $k$, $s$ and $t$ if and only if there is a twin in which every member has a constant quality and one curve of attention is the same for all. Among the constant exponents in (b) this is so only for $\beta=0$ and $\beta=1$. So if one knows that quality is constant, an exponent strictly between $0$ and $1$ does show. But the dates do not say whether it is.

\section{A test: are the dates too evenly spread?}

The picture of the bag leads to a test that needs no exact dates. Choose a window of time, a cut in it and a number $n\ge2$. Take the members with exactly $n$ links in the window, and count for each of them the links before the cut. Under a hidden cause each of the $n$ links comes before the cut with the same chance $p$, independently of the others. Here $p$ may differ from member to member. So with $m$ for the mean of $p$ among these members, the variance of the count is
\begin{equation}\label{var}
n\,m(1-m)+n(n-1)\operatorname{Var}(p)\;\ge\;n\,m(1-m).
\end{equation}
The right side is the variance for $n$ tosses of a coin. \textbf{If the variance is smaller than that, no hidden cause of the member can look like this,} not even one that changes with time (Figure~\ref{spread}).

\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{spread.pdf}
\caption{Members with five links in a window from 0 to 3, cut at 1.5. Colored: the chances of 0 to 5 links before the cut. Gray: five tosses of a coin with the same mean. \emph{Left:} the rate $e^{-t}+n$. \emph{Middle:} the rate $(1+n)\,e^{-t}$. \emph{Right:} hidden rates $5e^{-vt}$, where the speed $v$ is .1, .25, .5, 1, 2 or 4, each for one sixth of all members. The variance is divided by that of the coin.}
\label{spread}
\end{figure}

\lead{An exact test} In a sample the variance can also be small by chance. Shuffling shows how easily. Write ``before'' or ``after'' on a card for each of these links, shuffle the cards, and deal $n$ of them to each member. If at most 5 percent of all deals give a variance as small as the observed one, or a smaller one, reject the hidden causes. \textbf{This is wrong in at most 5 of 100 cases, however much the hidden causes of the members differ.} For $n=2$ it is an exact test that geneticists use \cite{WCA}. The appendix shows why it is fair, and Cohen and Sackrowitz have a general theorem of this kind \cite{CS}.

Three things matter. The window, the cut and $n$ must be chosen before looking at the data. (Whoever takes the best of many cuts finds an influence far too often where there is none.) Members with different numbers of links must not be shuffled together. And once the hidden causes are given, the links of different members must be independent. So if a newcomer links to several members at once, keep only one of these links, chosen by chance, before counting. This is enough if newcomers come by chance, at a hidden rate, and choose independently of each other.

For the rate $e^{-t}+n$ and 250 members with exactly two links, the test finds the influence in 94 of 100 cases, with a window from 0 to 3 and the cut at 1.8, the best of 29. In general, take members who are all alike and have no links when the window begins. If $a/b$ falls during the whole window, then for two links the variance is smaller than that of the coin at every cut. But the test has its limits.
\begin{itemize}
\item A smaller variance does not say what is at work. Links that hinder each other spread the dates evenly, too.
\item A variance that is not smaller shows nothing. Attraction with an exponent between $0$ and $1$ makes it larger.
\item Differences between members make it larger as well. For the rate $a(t)+n$ this does little harm if the members' own attraction $a$ differs in strength or fades at different speeds: in two examples, 250 and 600 members are enough to find it in 94 and 95 of 100 cases. But in an example in which it peaks at dates spread over the whole window, the variance is not smaller at any of 29 cuts.
\end{itemize}

\section{Two events that come close together}\label{close}

Now let influence and hidden causes act together. There are finitely many kinds of links, and $n=(n_1,n_2,\dots)$ are their numbers so far. Links come one at a time, those of kind $k$ at the rate $Z_k(t)\,g_k(n)$. The numbers $g_k(n)>0$ are the influence of the earlier links. The $Z_k$ are hidden rates. They may depend on each other and change with time in any way, but they are bounded, and links have no influence on them. We watch the members up to a date $T$. Write $n+e_j$ for one more link of kind $j$. Two events are \emph{possible together} at the date $t$ if there is a positive chance that the member has the numbers $n$ at $t$ and that the hidden rates of both events are positive.

\begin{theorem}\label{order}
\leavevmode
\begin{enumerate}
\item Let $j\ne k$. Take the members that reach the numbers $n$ and whose next two links, one of kind $j$ and one of kind $k$, come within a time $\ve$ of each other. As $\ve\to0$, the odds that $j$ comes first tend to
\[
\frac{g_j(n)\;g_k(n+e_j)}{g_k(n)\;g_j(n+e_k)}.
\]
\item Let links also get lost. Now $n$ counts the present links, and every link gets lost at a bounded hidden rate on which the other links have no influence. From each member take the first loss before $T-\ve$ of an old link, one that was there a time $\ve$ before. Keep the members that had lost no link until this earlier time and had the numbers $n$ then, that lose a link of kind $k$, and that get exactly one new link within the time $\ve$ before and after the loss, a link of kind $j$. As $\ve\to0$, the odds that it came before the loss tend to $g_j(n)/g_j(n-e_k)$.
\end{enumerate}
In both parts the two events must be possible together at dates of a positive total length, in (ii) for members that have lost no link before.
\end{theorem}

The hidden rates have dropped out. Two events that come close together meet nearly the same hidden rates, in whichever order they come. So without influence the odds are even, and uneven odds are a sign of influence.

\lead{One kind of link acts on another} Let $g_k(n)=\prod_j(1+n_j)^{\beta_{kj}}$. So $\beta_{kj}$ says how the links of kind $j$ act on new links of kind $k$. For the first two links of a member the odds in (i) are $2^{\beta_{kj}-\beta_{jk}}$, and after one link of kind $j$ they are $(3/2)^{\beta_{kj}}/2^{\beta_{jk}}$. If both pairs of events occur, these two numbers give both exponents, whatever the bounded hidden rates are. \textbf{So how one kind acts on another can be learned.} How a kind acts on itself cannot be learned in this way. If $0\le\beta_{kk}\le1$, if no other kind acts on it and if none of its links gets lost, its dates can never show it. To see this, stretch busy times and shrink quiet ones until $Z_k$ is $1$ throughout, and apply Theorem~\ref{one}. It gives a hidden rate with the same dates, which may become arbitrarily large.

In one example, the hidden rates of two kinds rise and fall together, and a link of the first kind doubles the rate of the second. If the first two links of a member are of different kinds and come within a time of $.1$, the odds that the first kind comes first are $1.89$. Without influence they are $1.02$. To tell odds of 2 to 1 from even odds, one needs about 100 such pairs.

\lead{Links that get lost} For one kind of link and $g(n)=(1+n)^\beta$, the odds in (ii) are $(1+1/n)^\beta$. \textbf{So if the other links have no influence on the loss of a link, no bounded hidden cause can imitate attraction by present links,} not even if it drives the losses as well. (The two events must be possible together, as in the theorem.) The theorem describes a test (Figure~\ref{losses}). Choose a short time $\ve$ in advance, take the cases with exactly one new link near the loss, and count how often it came before the loss. If links have no influence and the hidden rate of new links does not change during these two times, this is exactly like tossing a fair coin, because the loss was chosen without a look at the new links.

\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{losses.pdf}
\caption{New links around the loss of an old one. \emph{Left:} if present links attract, the rate of new links drops at the loss. \emph{Right:} the odds that the new link came first, in an example. Members start without links and are watched without an end, and they have one link when the two times begin. A hidden cause changes about once per unit of time between quiet and busy. In busy times links come ten times as fast and get lost ten times as slowly. In short times this no longer matters, and influence remains.}
\label{losses}
\end{figure}

If the members are independent, about 100 such cases are enough for $\beta=1$ if the members had one link when the two times began, and about 550 if they had three. (This is for very short times and for errors in 5 of 100 cases either way.) The time $\ve$ must be short for three reasons. If it is long, many members get several new links in it, and leaving them out can hide an attraction. If new links become rarer with time for another reason, more of them come before the loss without any influence. And if two members can link only once, a pair that links before the loss cannot link after it.

\section{If two members can link only once}\label{once}

In many networks two members can link only once. How much hidden causes can imitate then depends on what they belong to.

\lead{A hidden cause for each member} Let $M$ others be able to link to a member. While $n$ of them have linked, each of the rest links at the rate $r_n(t)>0$, a continuous function of the date. The hidden cause belongs to the member. This means: given the hidden cause, the $M$ others decide independently of each other, and all by the same law, when they link, or that they never do. If all dates up to $T$ have the same joint law as under the rule, call it a twin again. There is an exact condition like that of Theorem~\ref{one}. It is Theorem~\ref{many} in the appendix. From four others on, it gives the two main answers of Section~1 again.

\begin{corollary}\label{four}
Let $M\ge4$, and let $a$, $b$ and $h$ be positive. If each of the rest links at the rate $a(t)+b(t)\,n$, there is a twin if and only if $a/b$ never falls. For the rate $h(t)\,(1+n)^\beta$ with a constant $\beta$ there is one if and only if $0\le\beta\le1$. For the rate $3-2/2^n$ of the introduction there is none.
\end{corollary}

With fewer others, hidden causes can imitate more. With three, for example, they can imitate exponents up to about $3.2$.
The test of Section~2 works here as before, because all links of a member still come from one bag.

\lead{A hidden cause for each pair} Now every pair of members may have a hidden rate of its own, and the hidden rates of different pairs may depend on each other in any way. Given the hidden rates, the pairs link independently. A twin has again the same joint law of all dates up to $T$ as the rule. If nothing limits the hidden rates, the integral of a rate may become infinite at some date. The pair has then linked by this date. Let $S$ be the set of pairs that have linked so far. A free pair $e$, one that has not linked yet, links at the rate $h_e(t)\,\lambda_e(S)>0$, where $h_e$ is continuous. So the rate may depend on the whole network. There are finitely many pairs.

\begin{theorem}\label{pairs}
If nothing limits the hidden rates, every such rule has a twin. There is a twin with bounded hidden rates if and only if the order of two links does not matter, that is,
\[
\lambda_e(S)\,\lambda_f(S+e)=\lambda_f(S)\,\lambda_e(S+f)
\]
for all sets $S$ and all free pairs $e\ne f$.
\end{theorem}

So a condition on two links in a row decides about whole histories. It says that there is a score $\Phi$ for every network such that $\lambda_e(S)=\Phi(S+e)/\Phi(S)$. Many common rules have this form \cite{Bu}: popularity of the target with any exponent, also above $1$; a factor if the target has linked back; or, if links have no direction, the popularities of both ends multiplied, or a factor for every common friend. \textbf{So if every pair may have a hidden rate of its own, dates cannot show such an attraction by common friends.}

But effects of order can still show, if the hidden rates are bounded. For example, let links have directions, and let $u$ be more likely to follow $v$ if $u$ already follows someone who follows $v$. Suppose that so far there is only one link, from $w$ to $v$, and that $u$ begins to follow both at nearly the same time. Then $u$ more often follows $w$ first, and no bounded hidden rates can imitate this. They also cannot imitate that one kind of link speeds up another but not the other way round. If links have no direction and there are at least four members, they cannot imitate that the first common friend attracts and further ones add nothing. Nor can they imitate that the popularities of the two ends are added, if popularity is for both the same growing function of the number of links. The test of Section~2 is of no help if pairs have their own hidden rates: if half of the others can link only early and half only late, a member's dates are evenly spread without any influence.

\section{If you fit a growth model}

Suppose that you fit the rates $h_k(t)\prod_j(1+n_j)^{\beta_{kj}}$ to links of several kinds with known dates. Every exponent gets a number. What is behind it?
\begin{itemize}
\item \emph{A kind acts on itself with an exponent between $0$ and $1$, no other kind acts on it, and no link gets lost.} Then the number rests on an assumption about hidden differences between members, for example that there are none or that they are constant. Without such an assumption, hidden rates without a limit explain these dates just as well.
\item \emph{One kind acts on another, or links get lost at rates on which other links have no influence.} Then the order of events that come close together shows the influence, and bounded hidden rates drop out. So the fitted exponents can be checked, if enough such events occur.
\item \emph{The members' own attraction fades, but the pull of their links does not.} Then no hidden cause can look the same, and the dates can show this by being too evenly spread.
\item \emph{Two members can link only once.} Then one has to say what the hidden causes belong to. If it is the members, the answers are nearly the same. If it can be every single pair, only effects of order can tell the rule from bounded hidden rates, and nothing can tell it from unlimited ones.
\end{itemize}
The tests of Section~\ref{close} need one more assumption. Dates are never exact, so hidden causes must change slowly compared with the precision of the dates. If two kinds answer a common signal with different delays, the order of their links can mislead \cite{JL}. The test of Section~2 does not need exact dates. None of the tests has been tried on real data yet.

\section{What was known}

That hidden differences between people can look like influence is an old insight, from studies of accidents \cite{GY}, contagion \cite{Fe} and unemployment \cite{HB}. Economists call the two explanations state dependence and unobserved heterogeneity. For networks, Shalizi and Thomas showed how easily influence and hidden similarity are confused \cite{ST}. Lundberg found out in 1940 which rules have a twin of constant quality \cite{Lu}, and Cane, Pfeifer and Heller returned to them \cite{Ca,PH}. Gelastopoulos, Sage and van de Rijt found that every rule in which success breeds success has a twin with hidden talent that changes with time \cite{GSR}. There the hidden variable may fix the events themselves. Here it only sets rates, and chance does the rest. This is why exponents above $1$ have no twin in Corollary~\ref{rules}, and why unlimited hidden rates can do everything in Theorem~\ref{pairs}.

Kingman found out which renewal processes have a hidden cause \cite{Ki,DH}, where the cause may be any random measure and need not be a rate. In December 2026 Petrillo did this for a class of stationary self-exciting processes, in which every event adds a pull that depends on its own age \cite{Pe}: a hidden cause can look the same exactly if there is no pull or if the pull fades exponentially. The same paper treats several kinds of events and has tests that use the dates alone. One of them asks, like the test of Section~2, how often two events lie on different sides of a cut. Ozols adds a hidden cause to the pull \cite{Oz}. If it looks the same forward and backward in time and has enough finite moments, the dates determine the pull. In these processes the rate depends on the dates of the earlier events, here on their number.

A survey by Mai lists as an open problem when densities like the one in Theorem~\ref{density} are mixtures of independent draws \cite[Section 7.1]{Mai}. Shmalo solved it on December 1, 2026 \cite{Sh}, for measurable functions, and for smooth ones nearly in the form of Theorem~\ref{density}. This theorem was found here independently, but a month later. The question comes from birth processes, for which the survey asks it as well \cite[Remark 3.13]{Mai}. Theorem~\ref{many} answers it for positive continuous rates that depend on the date and on the number of events so far, and it can be derived from Shmalo's theorem. Theorem~\ref{one} uses the same construction for all numbers of links at once. Gnedin had the answer for densities that depend only on the smallest and the largest value \cite{Gn}, and for survival functions of the same form as in Theorem~\ref{density} the survey has one \cite[Theorem 6.2]{Mai}. Bertoin and Yor \cite{BY} have a formula for moments that are products like those in Theorem~\ref{one}(ii).

To compare the two orders of the same events is an old idea in economics \cite{HW}. In networks that are seen at a few dates and in which links can also end, it can tell the influence of common friends from hidden differences between pairs that stay constant \cite{DGS,GN}. In Section~\ref{once} they may change. Petrillo compares the two orders of two kinds of events at a short distance \cite{Pe}. The score in Theorem~\ref{pairs} is the usual one in the statistics of networks \cite{Bu}. That hidden causes only widen the spread of counts was pointed out by Cox, as Kingman reports \cite{Ki}, and Cadre, Massiot and Truquet test in this way whether a hidden cause varies at all \cite{CMT}. A search of the literature did not turn up Theorems~\ref{one} and \ref{pairs}, the corollaries or these uses of the tests, for a pull that gains and for links that get lost. Open are other rules that use the dates of the earlier links.

\section*{Appendix: proofs}

\lead{Moment sequences} Call $a_0,\dots,a_d$ a \emph{moment sequence of degree $d$} if $a_n=\int x^n\,\nu(dx)$ for a measure $\nu\ge0$ on $0\le x\le\infty$, where $x=\infty$ counts only for $a_d$. Such a sequence can also be written as $a_n=\sum_j\nu_j\,\alpha_j^n\beta_j^{d-n}$ with finitely many $\nu_j,\alpha_j,\beta_j\ge0$ (put $x=\alpha/\beta$). An infinite sequence is a moment sequence if $a_n=\int x^n\,\nu(dx)$ for all $n$, with a measure $\nu\ge0$ on $0\le x<\infty$. Four facts are needed.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item Sums and termwise products of moment sequences are moment sequences.
\item Limits of moment sequences are moment sequences. So $a_n=\E\,\alpha^n\beta^{d-n}$ is one for random $\alpha,\beta\ge0$, if these means are finite.
\item The numbers $a_0,\dots,a_d$ are a moment sequence of degree $d$ if and only if $\sum q_na_n\ge0$ for every polynomial $q(x)=\sum q_nx^n$ of degree at most $d$ with $q(x)\ge0$ for all $x\ge0$.
\item An infinite sequence is a moment sequence if and only if $a_0,\dots,a_d$ is one of degree $d$ for every $d$.
\end{enumerate}
For (M2) in degree $d$, arrange $\alpha_j+\beta_j=1$. Then $\sum\nu_j=\sum_n\binom dna_n$ stays bounded, and $d+1$ terms are enough. So moment sequences of degree $d$ form a closed convex cone, and (M3) says that a point outside is cut off by a plane. For infinite sequences, and for (M4), take measures that have the right first moments and a limit of them. All moments stay bounded, so they converge, too.

\begin{lemma}\label{step}
Let $d\ge2$. For $s\le t$ in an interval and $n=0,\dots,d$, let $c_n(s,t)>0$ be continuous with $c_0=1$ and $c_n(s,u)=c_n(s,t)\,c_n(t,u)$. Let $D_k=\log c_{k-1}-2\log c_k+\log c_{k+1}$. Then $c_0,\dots,c_d$ is a moment sequence of degree $d$ for all $s<t$ if and only if $D_1,\dots,D_{d-1}$ is one of degree $d-2$ for all $s<t$. The same is true for infinite sequences.
\end{lemma}

\begin{proof}
By (M4) the finite case is enough. \emph{If.} Fix $s<t$. Let first $D_k=w\,x^{k-1}$ with one number $x\ne1$ and $w\ge0$. Then $c_n=u^n\exp\bigl(w(x^n-1)/(x-1)^2\bigr)$ for some $u>0$, because both sides are $1$ for $n=0$ and the logarithms have the same second differences. These are the moments of $u\,x^N$, where $N$ is a Poisson number with the mean $w/(x-1)^2$. If $x=1$, then $c_n=u^ne^{wn^2/2}$, the moments of a lognormal variable. If $x=\infty$, so that only $D_{d-1}=w$ is not $0$, then $c_n=u^n$ for $n<d$ and $c_d=u^de^w$, which is a moment sequence as well. A sum of such $D_k$ belongs to a product of such $c_n$, and (M1) gives the claim.

\emph{Only if.} Let $q(x)=\sum q_k\,x^{k-1}$ have degree at most $d-2$, with $q\ge0$ for $x\ge0$. Cut $[s,t]$ into short steps. For each step let $e_n=c_n/c_1^{\,n}$. This is a moment sequence with $e_0=e_1=1$, and $e_n\ge1$ because $x^n\ge1+n(x-1)$. By (M3), applied to $(1-x)^2q(x)$,
\[
\sum_kq_k\bigl((e_{k-1}-1)-2(e_k-1)+(e_{k+1}-1)\bigr)\ge0 .
\]
Add this up over the steps. If they become shorter and shorter, all $e_n$ tend to $1$ uniformly. So the sum of the numbers $e_n-1\ge0$ has the same limit as the sum of the $\log e_n$, and this sum is $\log c_n(s,t)-n\log c_1(s,t)$ for every choice of the steps. The term with the factor $n$ drops out of the second differences. What remains is $\sum q_kD_k(s,t)\ge0$, and (M3) gives the claim.
\end{proof}

\lead{Proof of Theorem \ref{one}} Let $\rho_0=\exp(-\int_0^T\Lambda_0)$ and
\[
G_k(t)=\Lambda_{k-1}(t)\,\exp\Bigl(-\int_t^T(\Lambda_k-\Lambda_{k-1})\,du\Bigr),\qquad c_n(s,t)=\prod_{k\le n}\frac{G_k(s)}{G_k(t)} .
\]
Under the rule, links at $t_1<\dots<t_n$ and no others up to $T$ have the density $\rho_0\,G_1(t_1)\cdots G_n(t_n)$. For these $c_n$ the numbers $D_k$ of Lemma~\ref{step} are the increments of $\log(G_k/G_{k+1})$, and this is the left side of (i). So by the lemma, (i) says that $c_0,c_1,\dots$ is a moment sequence for all $s<t$. And the products in (ii) are $G_1(T)\cdots G_n(T)$.

\emph{Necessary.} Let $z$ be a twin and $Z$ its integral up to $T$. Then $\E[z(x_1)\cdots z(x_d)\,e^{-Z}]$ is the density of links at $x_1,\dots,x_d$ and no others, for almost all dates. Let $I=[s,s+\ve]$ and $J=[t-\ve,t]$. By (M2) the numbers $\E[(\int_Iz)^n(\int_Jz)^{d-n}e^{-Z}]$, $n=0,\dots,d$, are a moment sequence of degree $d$. Divide them by $\ve^d$ and let $\ve\to0$. The limit is $\rho_0\prod_{k\le n}G_k(s)\prod_{n<k\le d}G_k(t)$, which is $c_n(s,t)$ up to a factor that does not depend on $n$. As $d$ is arbitrary, (M4) gives (i). For (ii), take $\E[(\int_Jz)^ne^{-Z}]/\ve^n$ with $J=[T-\ve,T]$. The limit is $\rho_0\,\Lambda_0(T)\cdots\Lambda_{n-1}(T)$.

\emph{Enough.} Cut $[0,T]$ into $2^m$ equal steps, $0=u_0<\dots<u_{2^m}=T$. By (i) and the lemma there are independent random numbers $X_j\ge0$ with the moments $c_n(u_{j-1},u_j)$, and by (ii) an independent $Y\ge0$ with the moments $\Lambda_0(T)\cdots\Lambda_{n-1}(T)$. Let $z(u_j)$ be $Y$ times all $X_i$ with $i>j$. For dates $v_1\le\dots\le v_n$ on this grid, $X_{j+1}$ occurs in $z(v_i)$ exactly if $v_i\le u_j$. So the mean of $z(v_1)\cdots z(v_n)$ is $G_1(T)\cdots G_n(T)$ times the product over $j$ of the numbers $c_{N_j}(u_j,u_{j+1})$, where $N_j$ of the dates are at most $u_j$. The factors $G_k(u_j)/G_k(u_{j+1})$ in it lead from $T$ back to $v_k$, so that
\begin{equation}\label{mixed}
\E\,z(v_1)\cdots z(v_n)=G_1(v_1)\cdots G_n(v_n) .
\end{equation}
These numbers are the same on all finer grids. So all moments stay bounded as $m$ grows, and a diagonal choice gives a subsequence that converges in law to random numbers $z(v)$ for all the dates $v=iT/2^m$ together. The means of products converge as well, because higher moments stay bounded, so \eqref{mixed} holds for the limits. By \eqref{mixed}, $\E(z(v)-z(v'))^2$ tends to $0$ uniformly if $v'-v$ does. So $z$ extends to all of $[0,T]$ and is continuous in the mean square. It then has a measurable version, and \eqref{mixed} holds for all dates.

Let $Z=\int_0^Tz\,dt$, and give every path $z$ the additional weight $\rho_0\,e^{Z}$. The total weight is
\[
\rho_0\,\E\,e^{Z}=\sum_n\frac{\rho_0}{n!}\,\E\,Z^n=\sum_n\int_{t_1<\dots<t_n}\rho_0\,G_1(t_1)\cdots G_n(t_n)\,dt=1,
\]
because the last sum adds up the chances of $0,1,2,\dots$ links under the rule. So we have a hidden cause. Under it, links at $t_1<\dots<t_n$ and no others have the density $\E[\rho_0e^Z\cdot z(t_1)\cdots z(t_n)\,e^{-Z}]$, which is $\rho_0\,G_1(t_1)\cdots G_n(t_n)$. \qed

\emph{Random measures.} Let the links be a Poisson process with a random mean measure $\zeta$, and let their dates have the same law as under the rule. Then $\zeta$ has a density, so this is a twin. Indeed, $\frac12\E\,\zeta(I)^2e^{-\zeta([0,T])}$ is the chance of exactly two links that both lie in a span $I$. As the density of two links is bounded, this is at most $C|I|^2$ with some $C$. Now go on as at the end of the proof of Theorem~\ref{many}.

\emph{Constant quality.} If the rule has a twin and the left side of (i) is always $0$, then $c_n=c_1^{\,n}$, so the $X_j$ are not random, and $z(t)=Y\,G_1(t)/G_1(T)$. The weight only changes the law of $Y$. If conversely $z(t)=Y\eta(t)$, then the density of links at $t_1<\dots<t_n$ is $\eta(t_1)\cdots\eta(t_n)$ times a number that depends only on $n$. So all $G_k/\eta$ are constant, and the left side of (i) is $0$.

\lead{Proof of Corollary \ref{rules}} If infinitely many links can come up to $T$, there is no twin, because a hidden cause makes only finitely many. In all cases below that have a twin, the rates grow at most linearly with $n$, and only finitely many links come. So Theorem~\ref{one} is enough.

(a) The integral in (i) is $0$. With $\rho=a/b$ we have $\Lambda_k/\Lambda_{k-1}=(\rho+k)/(\rho+k-1)$, and
\[
\log\frac{\rho+k}{\rho+k-1}=\int_0^1x^{k-1}\,x^{\rho-1}\,\frac{1-x}{-\log x}\,dx .
\]
So the left side of (i) is $\int_0^1x^{k-1}\bigl(x^{\rho(s)-1}-x^{\rho(t)-1}\bigr)\frac{1-x}{-\log x}\,dx$. If $\rho$ never falls, this has the required form. If $\rho(t)<\rho(s)$, it is negative for $k=1$. Condition (ii) always holds: $b^n\rho(\rho+1)\cdots(\rho+n-1)$ are the moments of $b$ times a gamma variable with the shape $\rho$.

(c) Let $\sigma(n)=\lambda(n+1)-\lambda(n)$. The left side of (i) is $(\sigma(k-1)-\sigma(k))\int_s^th$. \emph{Only if.} By (i), $\sigma(k-1)-\sigma(k)=\int x^{k-1}\nu(dx)$ with a measure $\nu\ge0$. So the steps never grow, and as $\lambda$ stays positive, none is negative. So $\sigma(0)-\int(1+x+\dots+x^{n-1})\,\nu(dx)=\sigma(n)\ge0$ for all $n$. This forces $\nu$ to live on $x<1$, with $\int\nu(dx)/(1-x)\le\sigma(0)$, and $\sigma(n)=c+\int x^n\nu(dx)/(1-x)$ with $c\ge0$. The differences of $x^n$ alternate for $0\le x\le1$, and so do those of $\lambda$.

\emph{If.} By Hausdorff's theorem, $\sigma(n)=\int x^n\mu(dx)$ with a measure $\mu\ge0$ on $0\le x\le1$. So $\sigma(k-1)-\sigma(k)=\int x^{k-1}(1-x)\,\mu(dx)$, which is (i). For (ii), write
\begin{equation}\label{gauss}
\lambda(0)\cdots\lambda(n-1)=\prod_{j=0}^{m-1}\frac{\lambda(j)}{\lambda(n+j)}\;\prod_{k=0}^{n-1}\lambda(m+k) .
\end{equation}
Let $m\to\infty$. The steps of $\lambda$ never grow, so $\lambda(m+k)/\lambda(m)\to1$, and the last product can be replaced by $\lambda(m)^n$, the moments of a constant. In the other product, $1/\lambda(n+j)=\int_0^\infty e^{-y\lambda(n+j)}dy$. Here $\lambda(n+j)=\lambda(j)+cn+\int(1-x^n)\,\mu_j(dx)$ with $c\ge0$ and a measure $\mu_j\ge0$ on $0\le x<1$. So $e^{-y\lambda(n+j)}$ is, for fixed $y$ and $j$, a product or a limit of products of the sequences $e^{-ycn}$ and $e^{-w(1-x^n)}=e^{-w}\sum_r(w\,x^n)^r/r!$. All these are moment sequences, and by (M1) and (M2) the products \eqref{gauss} are, too.

(b) For $0\le\beta\le1$ we have
\[
2(1+k)^\beta-k^\beta-(2+k)^\beta=C_\beta\int_0^1x^{k-1}\,\frac{(1-x)^2}{(-\log x)^{1+\beta}}\,dx,\qquad C_\beta=\frac{\beta}{\Gamma(1-\beta)},\quad C_1=0 .
\]
So if $0\le\beta\le1$ between $s$ and $t$, the left side of (i) is $\int_0^1x^{k-1}\varphi(x)\,dx$ with
\[
\varphi(x)=\bigl(\beta(s)-\beta(t)\bigr)\frac{1-x}{-\log x}+\int_s^th\,C_\beta\,\frac{(1-x)^2}{(-\log x)^{1+\beta}}\,du .
\]
If $\beta$ never rises, then $\varphi\ge0$, and (ii) holds by the proof of (c) for $\lambda(n)=(1+n)^{\beta(T)}$. If $\beta(t)>\beta(s)$, then $\varphi(x)\,(-\log x)\to\beta(s)-\beta(t)<0$ as $x\to0$, so $\varphi$ is negative near $0$. The left sides of (i) are bounded, so a measure with these moments would live on $0\le x\le1$, where moments determine a measure. It would be $\varphi\,dx$, which is not $\ge0$. Now let $\beta(t)<0$ at some date $t$. A twin up to $T$ is also one up to $t$, and (ii) for this date requires $\Lambda_0\Lambda_1\ge\Lambda_0^2$, which fails. Finally let $\beta>1$ at some date. Then $\beta\ge\beta'>1$ on some span from $s$ to $t$, and the integral in (i) is at most $-C\,k^{\min(\beta'-2,0)}$ with some $C>0$, and the logarithms are at most of the size $1/k$. So the left side is negative for large $k$. \qed

\lead{The example of the introduction} Let $z_k=3/2^k$, $k=0,1,2,\dots$, be the hidden rates, with chances $w_k$ proportional to $(2/3)^k/\bigl((1-\frac12)(1-\frac14)\cdots(1-2^{-k})\bigr)$ at the start, and let $z_k$ double at the rate $3-z_k$. Then $(3-z_{k+1})\,w_{k+1}=2w_k$. Suppose that after some history with $n$ links the hidden rate is $z_k$ with a chance proportional to $w_kz_k^{\,n}$. As long as no link comes, the weight $v_k$ of $z_k$ changes at the rate $(3-z_{k+1})v_{k+1}-3v_k=(2/2^n-3)\,v_k$. So all weights shrink in proportion, and the next link comes at the rate $3-2/2^n$. It multiplies each weight by $z_k$, so the assumption holds again after it. At the start it holds with $n=0$.

\lead{Two links and a cut} Here is why in Section~2 the variance is smaller for $n=2$ and every cut $c$, if $\rho=a/b$ falls during the whole window. Let the window be $[0,T]$. Then $\varphi=G_1/G_2$ falls, because $\log\varphi$ has the increments of $\log(\rho/(\rho+1))$. Measure time by the integral of $G_2$. Then the two dates $s<t$ have a density proportional to $\varphi(s)$. Let $\ell$ and $\ell'$ be the lengths of the window before and after the cut, and let $\psi(\tau)$ be the value of $\varphi$ at the distance $\tau$ before it. Both links come before the cut, both after it, or one on each side, with chances proportional to
\[
A=\int_0^{\ell}\psi(\tau)\,\tau\,d\tau,\qquad B\le\varphi(c)\,\ell'^2/2,\qquad C=\ell'\int_0^{\ell}\psi\,d\tau .
\]
The variance is smaller than that of two tosses exactly if $4AB<C^2$. This holds if $2\varphi(c)\int_0^\ell\psi(\tau)\,\tau\,d\tau$ is less than $(\int_0^\ell\psi\,d\tau)^2$. Both are $0$ for $\ell=0$. Their derivatives are $2\varphi(c)\,\psi(\ell)\,\ell$ and $2\psi(\ell)\int_0^\ell\psi$, and the second is larger because $\psi>\varphi(c)$.

\lead{Why shuffling is fair} Let $r_i$ be the odds that a link of member $i$ comes before the cut, and let $j_i$ of its $n$ links do so. Given the hidden causes and the sum of the $j_i$, the chance of $j=(j_1,j_2,\dots)$ is proportional to $\prod_i\binom n{j_i}r_i^{\,j_i}$. The test does not ask which member has which number. So $\prod_ir_i^{\,j_i}$ can be replaced by its mean $M(j)$ over all orders of the $r_i$. In a random deal all $r_i$ are equal, and $M$ is constant. So with means over random deals, and with $f=1$ if $\sum j_i^2\ge c$ and $f=0$ if not, $\sum j_i^2\ge c$ has the chance $\E fM/\E M$. This has to be at least $\E f$. (If some links come before the cut for sure or never, take limits.) Say that $j$ gets \emph{more uneven} if a member gives a card ``before'' to another that has at least as many of them, for a card ``after''. Then $f$ does not fall, and $M$ does not either, by Muirhead's inequality. This is enough.

To see it, let every two cards change places at the rate $1$, again and again. So member $l$ gives a card ``before'' to member $i$ at the rate $j_l(n-j_i)$. A random deal stays random, and each exchange makes $j$ more or less uneven or only changes the order. If $y$ is more uneven than $x$, the processes that start from $x$ and from $y$ can run together so that this remains so, or both become equal up to order. It is enough to see this for $y=x+e_a-e_b$ with $x_a\ge x_b$. Exchanges without $a$ and $b$ are made in both at once. Another member $c$ gives to $a$ and $b$ together at the same rate in both, and gets from them at the same rate. Make as many of these exchanges as possible at once in both. In the others, $c$ gives to $a$ in the first process and to $b$ in the second, or gets from $b$ in the first and from $a$ in the second, and then both are equal. Exchanges between $a$ and $b$ are never made in both at once. They change $j_a-j_b$ by $2$. This difference is some $D\ge0$ in the first process and $D+2$ in the second, and $|D\pm2|\le D+2$ and $D\le D+2\pm2$. So the mean $M_t(x)$ of $M$ after the time $t$, from the start $x$, never falls when $x$ gets more uneven. The process looks the same backward. So the derivative of $\E fM_t$ is $-\frac12$ times the mean of the sum of $(f(y)-f(x))(M_t(y)-M_t(x))\ge0$ over all exchanges from $x$ to $y$. So $\E fM_t$ never rises, and it tends to $\E f\,\E M$. \qed

\lead{Proof of Theorem \ref{order}} (i) Let $w(x)$ be the chance, given the hidden rates, that the member has the numbers $n$ at the date $x$. The chance that links of the kinds $j$ and $k$ come next, in this order and within $\ve$ of each other, is
\[
g_j(n)\,g_k(n+e_j)\;\E\int w(x)\,Z_j(x)\int_x^{x+\ve}Z_k(y)\,q\;dy\,dx,
\]
where $q$ is the chance that no other link comes between them. As the hidden rates are bounded, $q\to1$ uniformly. Divided by $\ve$, the inner integral tends to $Z_k(x)$ for almost every $x$, by Lebesgue's theorem on differentiation. Everything is bounded, so the chance divided by $\ve$ tends to $g_j(n)\,g_k(n+e_j)$ times $\E\int w\,Z_jZ_k\,dx$. This last number is the same for the other order and cancels in the odds. It is not $0$, because the events are possible together.

(ii) Now let $x$ be the date of the loss. Given the hidden rates, let $w_\ve(x)$ be the chance that the member has the numbers $n$ at $x-\ve$ and has lost no link until then, multiplied by the mean total rate at which its links of kind $k$ get lost at $x$ in this case. As $\ve\to0$ it tends to the same quantity $w(x)$ with $x$ in the place of $x-\ve$. The new link comes at the rate $g_j(n)\,Z_j$ before the loss and $g_j(n-e_k)\,Z_j$ after it, and it has no influence on the loss. Histories in which still more happens near the loss have chances of the order $\ve^2$. So as in (i), the two chances divided by $\ve$ tend to $g_j(n)$ and $g_j(n-e_k)$, both multiplied by $\E\int w\,Z_j\,dx$. This is not $0$, because the events are possible together without an earlier loss. \qed

\lead{Independent draws in order} Write $x_{[1]}\le\dots\le x_{[d]}$ for the numbers $x_1,\dots,x_d$ in order. The next theorem is due to Shmalo \cite{Sh}, who has it for measurable functions as well. Here is a short proof for continuous ones, because Theorem~\ref{many} rests on it.

\begin{theorem}[Shmalo]\label{density}
Let $d\ge2$, and let $g_1,\dots,g_d$ be positive continuous functions on an interval $I$ such that
\[
f(x_1,\dots,x_d)=g_1(x_{[1]})\,g_2(x_{[2]})\cdots g_d(x_{[d]})
\]
is a probability density. Then $f$ is a mixture of laws of $d$ independent draws from one law if and only if for all $s<t$ in $I$ the increments from $s$ to $t$ of the functions $\log(g_k/g_{k+1})$, $k=1,\dots,d-1$, are a moment sequence of degree $d-2$.
\end{theorem}

\lead{Proof} Let $c_n(s,t)=\prod_{k\le n}g_k(s)/g_k(t)$. The $D_k$ of Lemma~\ref{step} are the increments in the theorem. So they are a moment sequence of degree $d-2$ for all $s<t$ exactly if $c_0,\dots,c_d$ is one of degree $d$. \emph{Necessary.} Let $p$ be the random law of one draw, and let $J$ and $J'$ be spans of the length $\ve$ with the ends $s$ and $t$. By (M2) the numbers $\E\,p(J)^n\,p(J')^{d-n}$ are a moment sequence. They are the integrals of $f$ over $n$ spans $J$ and $d-n$ spans $J'$. Divided by $\ve^d$ they tend to $c_n(s,t)\prod_kg_k(t)$.

\emph{Enough.} Let $u_0<\dots<u_m$ be dates in $I$. If all $x_i$ are among them, and $N_j$ of them are at most $u_j$, then
\[
f(x_1,\dots,x_d)=\prod_kg_k(u_m)\,\prod_{j<m}c_{N_j}(u_j,u_{j+1}),
\]
because the factors $g_k(u_j)/g_k(u_{j+1})$ that occur lead from $u_m$ back to $x_{[k]}$. Each factor is a sum $\sum_l\nu_l\prod_i(\alpha_l\text{ if }x_i\le u_j,\ \beta_l\text{ if not})$. Multiply out. So if all dates between $u_0$ and $u_m$ are rounded up to the next $u_j$, $f$ becomes a sum with positive weights of products $P(x_1)\cdots P(x_d)$, and this is a mixture of independent draws up to a constant factor. With finer cuts and growing spans these laws converge to $f$. The laws on $I$ with its ends added are a compact set, and the law of $d$ draws depends continuously on the law of one. So the limit is a mixture, too. Nothing lies on the added ends, because $f$ is a density. \qed

\lead{If others can link only once} Let $M$ others be able to link to a member, at the rates $r_n(t)$ of Section~\ref{once}. So the total rate is $R_n=(M-n)\,r_n$.

\begin{theorem}\label{many}
Let $M\ge2$. The rule has a twin with a hidden cause that belongs to the member if and only if
\begin{enumerate}
\item for all dates $s<t$ the numbers
\[
\log\frac{r_{k-1}(t)}{r_k(t)}-\log\frac{r_{k-1}(s)}{r_k(s)}+\int_s^t\bigl(2R_k-R_{k-1}-R_{k+1}\bigr)\,du,\qquad k=1,\dots,M-1,
\]
are a moment sequence of degree $M-2$, and
\item the products $r_0(T)\cdots r_{n-1}(T)$, $n=0,\dots,M$, are a moment sequence of degree $M$.
\end{enumerate}
\end{theorem}

\lead{Proof} Under the rule, the dates of the $M$ others have a density that is, up to a constant, the product over the ordered dates of
\[
g_k(t)=r_{k-1}(t)\,\exp\Bigl(-\int_t^T(R_k-R_{k-1})\,du\Bigr),
\]
with the factor $1$ for each of the others who never links. The increments of $\log(g_k/g_{k+1})$ are the numbers in (i). Given the hidden cause, the dates are $M$ independent draws from one law on the dates up to $T$ and ``never''. So the proof of Theorem~\ref{density} applies, with ``never'' as one more point after $T$. The only new factor is $c_n(T,\text{never})=g_1(T)\cdots g_n(T)=r_0(T)\cdots r_{n-1}(T)$, and this is (ii).\par The hidden cause is then a rate, which may be unbounded. Indeed, the density of the dates under the rule is bounded. So with some $C$ the mean of $p(J)^M$ is at most $C|J|^M$ for every span $J$ of dates. Halve the spans again and again, and add up $p(J)^M/|J|^{M-1}$ over all spans. These sums never fall, because $x^M$ is convex, and their means are at most $CT$. So they stay bounded for almost every law $p$ that occurs, and as $M\ge2$, such a law has a density on the dates. \qed

\lead{Proof of Corollary \ref{four}} Let $r_n=a+bn$. Then $2R_k-R_{k-1}-R_{k+1}=2b$. So the numbers in (i) are those in the proof of Corollary~\ref{rules}(a), plus $2\int_s^tb$ for every $k$. If $\rho=a/b$ never falls, they are a moment sequence, and (ii) holds as before. If $\rho(t)<\rho(s)$, use (M3) with $(1-x)^2$, which is possible from $M=4$ on. The first number minus twice the second plus the third is $\int_0^1(x^{\rho(s)-1}-x^{\rho(t)-1})\frac{(1-x)^3}{-\log x}\,dx<0$, so they are not a moment sequence.

Now let $r_n(t)=h(t)\,\lambda(n)$, $R(n)=(M-n)\,\lambda(n)$ and $d_n=2R(n+1)-R(n)-R(n+2)$. The numbers in (i) are $d_{k-1}\int_s^th$. Here (ii) follows from (i). To see this, let $h$ go on after $T$ with an infinite integral. Then all $M$ others link in the end, and by Theorem~\ref{density} there is a twin for all dates, so also one up to $T$. For $\beta=0$ and $\beta=1$ all $d_n$ are $0$ or $2$. For $0<\beta<1$ we have $(1+n)^\beta=1+\int_0^1(1-x^n)\,\kappa(x)\,dx$ with $\kappa(x)=C_\beta\,(-\log x)^{-1-\beta}$, and integration by parts gives
\[
d_n=\int_0^1x^n(1-x)^2\bigl((M+1)\,\kappa(x)+x\,\kappa'(x)\bigr)\,dx .
\]
As $\kappa$ grows, this is a moment sequence.

For $M=3$ and $\beta\ge0$, (i) only asks that $d_0=4\cdot2^\beta-3-3^\beta$ and $d_1=2(3^\beta-2^\beta)$ are not negative. This is so up to $\beta\approx3.21$. For $M\ge4$ let $u$, $v$, $w$ be the last three steps of $\lambda$ up to $\lambda(M-1)$. The last three of the $d_n$ are $4u-2v$, $3v-w$ and $2w$. In a moment sequence $(4u-2v)\cdot2w\ge(3v-w)^2$, and this is the same as $8(uw-v^2)\ge(v-w)^2$. So if $v^2\ge uw$, then $v=w$. For $3-2/2^n$ we have $v^2=uw$ but $v\ne w$. For $\beta>1$ the steps grow, and $v^2\ge uw$, because they are integrals of the log-concave function $\beta y^{\beta-1}$ over neighboring spans of length $1$. So in both cases there is no twin. For $\beta<0$ condition (ii) fails, because it requires $r_0r_1\ge r_0^2$. \qed

\lead{Proof of Theorem \ref{pairs}} Let $x_e$ be the date at which the pair $e$ links, or ``never'', and let $S(u)$ be the set of pairs that have linked up to $u$.

\emph{Unlimited rates.} Fix a set $S$. The density of links of exactly the pairs in $S$ at the dates $x_e$ is positive and continuous where the dates are distinct. So it is almost everywhere a sum of countably many boxes with positive weights. (Cut the dates into smaller and smaller cubes, and add in each cube what the lowest value there has gained.) The hidden cause draws $S$ and a box with these chances. Each pair in $S$ then links at a date that is uniform on its side of the box, and the other pairs never link.

\emph{Bounded rates, necessary.} By the proof of Theorem~\ref{order}, with pairs in the place of kinds, two close links of $e$ and $f$ after the links $S$ come in both orders equally often under bounded hidden rates. Under the rule the odds are $\lambda_e(S)\lambda_f(S+e)$ to $\lambda_f(S)\lambda_e(S+f)$.

\emph{Bounded rates, enough.} The product of the numbers $\lambda$ along a history does not change if two links in a row are swapped. So it depends only on the set $S$ of pairs that have linked up to $T$. Call it $\Phi(S)$. Let $\rho_u(A)=\sum_{e\notin A}h_e(u)\,\lambda_e(A)$ be the total rate. The density of a history is $e^{L}\prod_{e\in S}h_e(x_e)$ with
\[
L=\log\Phi(S(T))-\int_0^T\rho_u(S(u))\,du .
\]
Now $S(u)=A$ is true exactly if $x_e\le u$ for the pairs in $A$ and $x_e>u$ for the others. So $L$ is a sum and integral of terms $w\prod_ea_e(x_e)$, where every $a_e$ has only the values $0$ and $1$. Let $W$ be the total of the $|w|$, and let $q$ be the number of pairs. Choose a whole number $N$ with $2^q(e^{W/N}-1)\le1$. By the exponential series, $e^{L/N}$ is $1$ plus terms of the same form with a total of at most $e^{W/N}-1$. Now comes a trick with signs. Let $|b_e|\le\frac12$. The mean of $\prod_e(1+\sigma_eb_e)$ over all signs $\sigma_e=\pm1$ with the product $+1$ is $1+\prod b_e$, and with the product $-1$ it is $1-\prod b_e$, because all other products cancel. Use it with $b_e=a_e/2$ in
\[
1+\sum w\prod a_e=\Bigl(1-\sum2^q|w|\Bigr)+\sum2^q|w|\Bigl(1\pm\prod b_e\Bigr),
\]
where $\pm$ is the sign of $w$. So $e^{L/N}$ is a mixture of products of functions of the single $x_e$ with values between $\frac12$ and $\frac32$. Its power $e^L$ is then a mixture of products $\prod_e\varphi_e(x_e)$ with values of $\varphi_e$ between $2^{-N}$ and $(3/2)^N$. So the density of the history is a mixture of products, one factor for each pair: $h_e\varphi_e$ for a date up to $T$, and $\varphi_e$ for ``never''. Divide each factor by its total mass, and multiply the weight of the product by these masses. The new weights add up to $1$, because all histories together have the chance $1$. So the weights draw a hidden cause, and given it, the pairs link independently. And the hidden rate of a pair, its density divided by the chance that it has not linked yet, is at most $3^N\max h_e$. \qed

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program. Its results are offered as proof candidates. No priority claim is made. The programs check examples and are not a part of the proofs. Version 2 corrects the remark on constant quality after Theorem~\ref{one}, which was false as it stood, and adds \cite{Oz}.\par}

\vspace{3pt}
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}
\end{document}